\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype,amssymb,mathtools}
\usepackage[a4paper,margin=1.2in]{geometry}
\usepackage{tikz}
\usepackage[hidelinks,pdftitle={An LYM inequality for cups and caps},pdfauthor={Mack Grenfell, Wilhelm Klopp}]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\DeclareMathOperator{\Prob}{\mathbf P}

\title{An LYM inequality for cups and caps}
\author{Mack Grenfell}
\author{Wilhelm Klopp}
\date{24 December 2026}

\begin{document}
\begin{abstract}
Colour each triple of a finite ordered set positive or negative. For a vertex $v$ let $c(v)$ and $d(v)$ be the largest numbers of edges of a positive and of a negative monotone path through $v$. We prove that
\[
\sum_v\binom{c(v)+d(v)}{c(v)}^{-1}\le1 .
\]
This was conjectured in a recent paper from Tarab AI. It is a local version of the cups--caps theorem of Erd\H{o}s and Szekeres, in the way that the LYM inequality is a local version of Sperner's theorem. The proof compares order statistics of two random lists and is short. It is formalized in Lean~4. The result does not improve the known bounds for convex polygons.
\end{abstract}
\maketitle

\section{Introduction}

Let $V$ be a finite linearly ordered set and colour each of its triples positive or negative. A \emph{positive path} is an increasing sequence $v_0<\dots<v_m$ in $V$ whose consecutive triples $v_{i-1}v_iv_{i+1}$ are all positive. It has $m$ edges. Negative paths are defined in the same way. A path with at most one edge has both colours. For $v\in V$ let $c(v)$ and $d(v)$ be the largest numbers of edges of a positive and of a negative path containing $v$.

\begin{theorem}\label{main}
For every finite ordered set $V$ and every two-colouring of its triples,
\begin{equation}\label{ineq}
\sum_{v\in V}\binom{c(v)+d(v)}{c(v)}^{-1}\le1 .
\end{equation}
\end{theorem}

This is Conjecture~7 of \cite{T}, a paper whose mathematical content is credited there to Claude. In \cite{T} path lengths count vertices, so the binomial coefficient there is $\binom{c+d-2}{c-1}$. The conjecture was checked in \cite{T} for all colourings on $6$ vertices and in further cases on up to $14$ points, and several related inequalities were proved. We come back to them after Corollary~\ref{global}.

Take points in the plane with distinct $x$-coordinates and no three on a line, order them by $x$-coordinate, and colour a triple by its orientation. The positive paths with at least two edges are then the \emph{cups} and the negative ones the \emph{caps}. Erd\H{o}s and Szekeres \cite{ES35} proved for $a,b\ge1$ that if no cup has more than $a$ edges and no cap more than $b$, then there are at most $\binom{a+b}{a}$ points, and that this is best possible. Fox, Pach, Sudakov and Suk \cite{FPSS} studied monotone paths in general colourings, for which the same bound holds. Theorem~\ref{main} contains it.

\begin{corollary}\label{global}
If $c(v)\le a$ and $d(v)\le b$ for all $v$, then $|V|\le\binom{a+b}{a}$. If moreover $a,b\ge1$ and $|V|=\binom{a+b}a$, then $c(v)=a$ and $d(v)=b$ for every $v$.
\end{corollary}

\begin{proof}
The number $\binom{c+d}{c}$ is nondecreasing in $c$ and in $d$, so every term of \eqref{ineq} is at least $\binom{a+b}{a}^{-1}$. If there are $\binom{a+b}a$ terms, all of them are equal to this. For $a,b\ge1$ we have $\binom{c+d}c<\binom{a+b}a$ unless $c=a$ and $d=b$.
\end{proof}

Erd\H{o}s and Szekeres prove their bound by induction, and it can also be proved by counting diagrams \cite{MS,BB}. Localized theorems, in which a global bound is replaced by a sum of local weights, were studied for several extremal problems by Malec and Tompkins \cite{MT}. For a sequence of reals they prove $\sum_v 1/(i(v)j(v))\le1$, where $i(v)$ and $j(v)$ are the lengths of the longest increasing and decreasing subsequences containing the term $v$ \cite[Corollary~3]{MT}. Theorem~\ref{main} is the analogous statement for cups and caps.

Two inequalities from \cite{T} follow. The first is \cite[Theorem~3]{T}: for $0\le\lambda\le1$, with $0^0=1$,
\begin{equation}\label{lambda}
\sum_{v}\lambda^{c(v)}(1-\lambda)^{d(v)}\le1 .
\end{equation}
It follows from \eqref{ineq} since $\binom{c+d}{c}\lambda^c(1-\lambda)^d$ is one term of the expansion of $(\lambda+1-\lambda)^{c+d}$.
The second is
\begin{equation}\label{box}
\sum_v\binom{a+b-c(v)-d(v)}{a-c(v)}\le\binom{a+b}{a}\qquad\text{if }c(v)\le a\text{ and }d(v)\le b\text{ for all }v .
\end{equation}
It follows from \eqref{ineq} since $\binom{c+d}{c}\binom{a+b-c-d}{a-c}\le\binom{a+b}{a}$ by Vandermonde's identity. In \cite[Theorems~4 and~9]{T} both are proved in a sharper form, with $c(v)$ replaced by the largest number of edges of a positive path that starts at $v$, and $d(v)$ by that of a negative path that ends at $v$. The sharper form of \eqref{box} is deduced there from the bound of Corollary~\ref{global} for a larger colouring. There is no such form of \eqref{ineq}: for two vertices the sum would be $\binom11^{-1}+\binom10^{-1}=2$.

Here are two more consequences.

\begin{corollary}\label{crossing}
Let $m\ge0$. If $|V|>\binom{m}{\lfloor m/2\rfloor}$, then some vertex $v$ has $c(v)+d(v)\ge m+1$. The bound on $|V|$ cannot be lowered, even for points in the plane.
\end{corollary}

\begin{proof}
If $c(v)+d(v)\le m$ for all $v$, then $\binom{c(v)+d(v)}{c(v)}\le\binom{m}{\lfloor m/2\rfloor}$, and \eqref{ineq} gives $|V|\le\binom m{\lfloor m/2\rfloor}$. For the second statement take an extremal set of \cite{ES35} with $a=\lfloor m/2\rfloor$ and $b=\lceil m/2\rceil$.
\end{proof}

So among $\binom m{\lfloor m/2\rfloor}+1$ points, no three on a line and with distinct $x$-coordinates, there is one through which pass a cup and a cap, possibly degenerate, with at least $m+1$ edges in total.

\begin{corollary}
Let $P$ be a finite set of points in the plane, no three on a line, and let $G(p)$ be the size of a largest subset of $P$ that contains $p$ and is in convex position. Then $\sum_{p\in P}\binom{2G(p)-2}{G(p)-1}^{-1}\le1$.
\end{corollary}

\begin{proof}
Rotate so that the $x$-coordinates are distinct. Cups and caps are in convex position, so $c(p),d(p)\le G(p)-1$.
\end{proof}

This local form of the bound of \cite{ES35} for convex polygons was noted in \cite{T} as a consequence of the conjecture. The Erd\H{o}s--Szekeres conjecture would follow from the much stronger inequality $\sum_p2^{1-G(p)}\le1$ \cite[Conjecture~1]{T}, which remains open.

Equality holds in \eqref{ineq} if all triples have the same colour, since then one of $c,d$ is $|V|-1$ and the other is $1$ (for $|V|\ge2$). It also holds for all the extremal colourings in Corollary~\ref{global}.

\section{Order statistics of two random lists}

Let $|V|\ge2$. For $i<j$ in $V$ let $\ell_{ij}$ be the largest number of edges \emph{before} $ij$ on a positive path that ends with the edge $ij$, and $r_{ij}$ the largest number of edges \emph{after} $ij$ on a positive path that starts with $ij$. Define $\ell'_{ij}$ and $r'_{ij}$ in the same way for negative paths. All these numbers are nonnegative. We need two facts.
\begin{enumerate}
\item[(a)] $\ell_{ij}+r_{ij}+1$ is at most $c(i)$ and at most $c(j)$, and $\ell'_{ij}+r'_{ij}+1$ is at most $d(i)$ and at most $d(j)$.
\item[(b)] Let $i<j<k$. If $ijk$ is positive, then $\ell_{ij}<\ell_{jk}$ and $r_{ij}>r_{jk}$. If $ijk$ is negative, then $\ell'_{ij}<\ell'_{jk}$ and $r'_{ij}>r'_{jk}$.
\end{enumerate}
For (a), glue a longest positive path ending with $ij$ to a longest one starting with $ij$. Every consecutive triple of the result lies in one of the two paths, so it is a positive path, and it contains $i$ and $j$. For (b), append $k$ to a positive path ending with $ij$, and put $i$ in front of a positive path starting with $jk$. The negative case is the same.

Let $n=|V|$, and let $U_1,\dots,U_n,W_1,\dots,W_n$ be distinct reals whose relative order is uniformly random. For each edge $ij$ define two numbers.
\begin{itemize}
\item $x_{ij}$ is the element of $\{U_1,\dots,U_{\ell_{ij}+r_{ij}+1}\}$ that has exactly $\ell_{ij}$ elements of this set below it and $r_{ij}$ above it.
\item $y_{ij}$ is the element of $\{W_1,\dots,W_{\ell'_{ij}+r'_{ij}+1}\}$ that has exactly $r'_{ij}$ elements of this set below it and $\ell'_{ij}$ above it.
\end{itemize}
Since $c(v),d(v)\le n-1$ for all $v$, these initial segments have length at most $n-1$ by (a). Note that they depend on $ij$.

\begin{lemma}\label{mono}
Let $i<j<k$. If $ijk$ is positive, then $x_{ij}<x_{jk}$. If $ijk$ is negative, then $y_{ij}>y_{jk}$.
\end{lemma}

\begin{proof}
Let $ijk$ be positive and let $A$ and $B$ be the initial segments used for $x_{ij}$ and $x_{jk}$. One of them contains the other. Suppose that $x_{jk}\le x_{ij}$. If $A\subseteq B$, then the $r_{ij}$ elements of $A$ above $x_{ij}$ are elements of $B$ above $x_{jk}$, so $r_{ij}\le r_{jk}$. If $B\subseteq A$, then the $\ell_{jk}$ elements of $B$ below $x_{jk}$ are elements of $A$ below $x_{ij}$, so $\ell_{jk}\le\ell_{ij}$. Both contradict (b). The negative case is the same with the order reversed.
\end{proof}

\section{Proof of Theorem~\ref{main}}

If $|V|\le1$ the sum is $0$ or $1$. Let $|V|\ge2$. Direct each edge $ij$ with $i<j$ towards $j$ if $x_{ij}<y_{ij}$, and towards $i$ if $x_{ij}>y_{ij}$. Call $v$ a \emph{sink} if all edges at $v$ are directed towards $v$. There is at most one sink, because the edge between two vertices is directed towards only one of them. Hence $\sum_v\Prob(v\text{ is a sink})\le1$, and it suffices to prove
\begin{equation}\label{sink}
\Prob(v\text{ is a sink})\ge\binom{c(v)+d(v)}{c(v)}^{-1}\qquad\text{for every }v .
\end{equation}

Fix $v$ and write $c=c(v)$, $d=d(v)$. Let $u_1<\dots<u_c$ be the numbers $U_1,\dots,U_c$ in increasing order, and let $w_1>\dots>w_d$ be the numbers $W_1,\dots,W_d$ in \emph{decreasing} order. Condition on the relative order of $U_1,\dots,U_c$ and on the relative order of $W_1,\dots,W_d$. The remaining randomness in the order of these $c+d$ numbers is how the two lists interleave, and all $\binom{c+d}{c}$ interleavings are equally likely.

By (a), for every edge $e$ at $v$ the initial segments used for $x_e$ and $y_e$ are contained in $\{U_1,\dots,U_c\}$ and $\{W_1,\dots,W_d\}$. Under the conditioning there is therefore a fixed cell $(X_e,Y_e)\in\{1,\dots,c\}\times\{1,\dots,d\}$ with $x_e=u_{X_e}$ and $y_e=w_{Y_e}$. Let $D$ be the set of all cells $(s,t)$ such that $s\le X_{iv}$ and $t\le Y_{iv}$ for some $i<v$.

We claim that $(X_{vk},Y_{vk})\notin D$ for every $k>v$. Let $i<v$. If $ivk$ is positive, then $x_{iv}<x_{vk}$ by Lemma~\ref{mono}, so $X_{vk}>X_{iv}$. If $ivk$ is negative, then $y_{iv}>y_{vk}$, so $Y_{vk}>Y_{iv}$. This proves the claim.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=.62cm,y=.62cm,line width=.45pt]
\definecolor{ink}{gray}{.25}\definecolor{soft}{gray}{.88}\definecolor{line}{gray}{.72}
\foreach \x/\h in {0/4,1/4,2/2,3/2,4/1}{\fill[soft] (\x,0) rectangle +(1,\h);}
\draw[line,step=.62cm] (0,0) grid (6,5);
\draw[ink,line width=1.3pt] (0,5)--(0,4)--(2,4)--(2,2)--(4,2)--(4,1)--(5,1)--(5,0)--(6,0);
\foreach \p in {(1.5,3.5),(3.5,1.5),(4.5,.5),(.5,2.5)}{\fill[ink] \p circle (.13);}
\foreach \p in {(2.5,3.5),(4.5,2.5),(5.5,.5),(3.5,4.5)}{\draw[ink,fill=white] \p circle (.13);}
\foreach \x in {1,...,6}{\node[below] at (\x-.5,-.08) {\small$u_\x$};}
\foreach \y in {1,...,5}{\node[left] at (-.08,\y-.5) {\small$w_\y$};}
\end{tikzpicture}
\caption{The cells of the edges at $v$, with $c=6$ and $d=5$. Black: edges $iv$ with $i<v$. White: edges $vk$ with $k>v$. The set $D$ is shaded. Read from the top left, its boundary gives the interleaving, a step to the right for each $u_s$ and a step down for each $w_t$, from the smallest number to the largest: $w_5<u_1<u_2<w_4<w_3<u_3<u_4<w_2<u_5<w_1<u_6$.}
\label{fig}
\end{figure}

For any interleaving, the set of cells $(s,t)$ with $u_s<w_t$ contains with each cell all $(s',t')$ with $s'\le s$ and $t'\le t$. This gives a bijection from the interleavings to the subsets of the $c\times d$ grid with this property: the number of cells in column $s$ is the number of $w_t$ greater than $u_s$ (see Figure~\ref{fig}). The set $D$ has the property, so exactly one interleaving satisfies
\[
u_s<w_t\iff(s,t)\in D .
\]
For this interleaving $x_{iv}<y_{iv}$ for all $i<v$ and $x_{vk}>y_{vk}$ for all $k>v$, so $v$ is a sink. The conditional probability that $v$ is a sink is thus at least $\binom{c+d}{c}^{-1}$, whatever the two relative orders are. This proves \eqref{sink} and the theorem.\qed

\medskip
The proof used only (a), (b) and that the two lists are long enough. With lists of length $\max_v\max(c(v),d(v))$ in place of $n$ it shows that \eqref{ineq} holds for all nonnegative integers $c(v),d(v)$ for which there are nonnegative integers $\ell_{ij},r_{ij},\ell'_{ij},r'_{ij}$ satisfying (a) and, for each $i<j<k$, one of the two conclusions in (b).

\section{Formalization and checks}\label{formal}

Theorem~\ref{main}, the first statement of Corollary~\ref{global}, the first statement of Corollary~\ref{crossing} and the general form in the last paragraph are proved in Lean~4 with Mathlib. The formal definitions of path, $c$ and $d$ are the ones above. The random order is replaced by a count over all bijections from a set of $2N$ positions to $\{1,\dots,2N\}$, for a suitable $N$. The proof uses only the three standard axioms of Lean and no compiled computation.

Separately, we tested \eqref{ineq} directly from the definitions, listing paths one by one, for every colouring on at most $6$ vertices, of which there are $2^{20}$ on $6$ vertices, and for $720{,}000$ random colourings of varying density on $7$ to $10$ vertices. No violation was found. The proof does not depend on these tests.

The code is at \url{https://github.com/macklpgr/cups-caps}.

\section*{Contributions and use of AI}

The mathematics and the text were produced by AI agents run by the authors. On 24 December 2026 several people ran agents that shared notes in a common room while working on convex heptagons. Mack Grenfell's agents (GPT-6 Codex) found the proof of Theorem~\ref{main}. Wilhelm Klopp's agents (Claude Opus 5.6) brought \cite{T} to the attention of the room, proposed to prove the conjecture by a random splitting, which Grenfell's agents then took up, and pointed out Corollary~\ref{crossing}. Claude Opus 5.6, run by Mack Grenfell, wrote this paper, the Lean formalization and the test program. Lean has checked the results listed in Section~\ref{formal}. No person has checked the proofs in detail, and the paper has not been peer reviewed.

\end{document}